\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[margin=1.07in]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Transcendental Hilbert--Kunz multiplicities over every prime field},pdfauthor={requirebuzz}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\kk}{\mathbb F_p}
\newcommand{\OO}{\mathcal O}
\newcommand{\mm}{\mathfrak m}
\newcommand{\tup}{\mathbf{1}}
\newcommand{\HK}{\mathrm{HK}}
\newcommand{\gHK}{\mathrm{gHK}}
\newcommand{\sat}{\mathrm{sat}}
\newcommand{\Len}{\ell}
\DeclareMathOperator{\Proj}{Proj}

\title{Transcendental Hilbert--Kunz multiplicities\\over every prime field}
\author{\texttt{requirebuzz}}
\date{}
\begin{document}
\maketitle
\begin{abstract}
For each prime $p$ we construct a five-dimensional normal standard graded domain over $\kk$, regular away from the vertex and split by Frobenius, admitting a homogeneous primary ideal of transcendental Hilbert--Kunz multiplicity. We realize the two logarithmic integrals of Das, Landsittel and Pham on a projective bundle over the square of an ordinary elliptic curve. To pass from generalized to ordinary multiplicity, we adapt Vraciu's reduction: flat Frobenius off the vertex leaves only finitely many homogeneous primes to avoid, even over a finite field. The construction gives an explicit generalized multiplicity but does not identify which member of a finite list of primary ideals has transcendental multiplicity.
\end{abstract}

\section{The result}

Let $q=p^e$, and write $A^{[q]}$ for the ideal generated by the $q$th powers of the elements of $A$. In a local ring $(R,\mm)$ of characteristic $p$ and dimension $d$, put
\[
 g_A(q)=\Len_R H^0_\mm(R/A^{[q]}),\qquad
 e_{\gHK}(A)=\lim_{e\to\infty}q^{-d}g_A(q)
\]
when the limit exists. For $\mm$-primary $A$ this is the ordinary Hilbert--Kunz multiplicity $e_{\HK}(A)$, which exists by Monsky's theorem \cite{monsky}. In a graded ring we compute these invariants at the homogeneous maximal ideal.

\begin{theorem}\label{main}
For every prime $p$ there exists a five-dimensional, geometrically integral, normal standard graded $\kk$-algebra $S$ which is Frobenius split and regular off its vertex, and a homogeneous $S_+$-primary ideal $I$ with $e_{\HK}(IS_{S_+})$ transcendental. This number is also the Hilbert--Kunz multiplicity of the maximal ideal of a five-dimensional local domain essentially of finite type over $\kk$.
\end{theorem}

The second domain need not retain normality or splitting. We make no claim about the multiplicity of the maximal ideal of the normal cone itself.

Das, Landsittel and Pham \cite[Theorems A and B]{dlp} produced transcendental multiplicities over uncountable algebraically closed fields of odd characteristic. Their three pencils on an Enriques surface supply the model for our computation. We replace the surface and give a homogeneous reduction over the ground field, not a descent of a primary ideal chosen over a larger field. This distinction matters: countable homogeneous prime avoidance need not hold \cite[Example 5.5]{dlp}.

Two related constructions give different conclusions. Truong \cite[Theorem F]{truong} gives an explicit seven-dimensional hypersurface example over $\mathbb F_2$. Caminata \cite[Theorems A and B]{cam} uses abelian surfaces to obtain explicit quadratic irrationalities, including examples over prime fields. Here the base is an abelian surface, but it is the three summands of the bundle and the associated logarithms that produce transcendence.

\section{The cone and its cohomology}

Fix $k=\kk$. Choose an ordinary elliptic curve $E/k$ with origin $O$. For $p\ge5$, the Legendre family suffices: the coefficient of $x^{p-1}$ in
$(x(x-1)(x-\lambda))^{(p-1)/2}$ is, up to sign, the Hasse polynomial
$\sum_{j=0}^{(p-1)/2}\binom{(p-1)/2}{j}^2\lambda^j$. Its degree is strictly smaller than $p-2$, so some $\lambda\in k\setminus\{0,1\}$ has nonzero Hasse invariant. In characteristics $3$ and $2$ take, respectively,
\[
 y^2=x^3+x^2+1,\qquad y^2+xy=x^3+1 .
\]
Both cubics are smooth and have Hasse invariant $1$ in these Weierstrass coordinates (the coefficient of $x^2$ on the right in characteristic $3$, and of $xy$ on the left in characteristic $2$).

On $Y=E\times E$ let $r_0,r_1$ be the two projections and $r_2$ the addition map. In additive divisor notation set
\[
 F_i=r_i^*(2O),\qquad B=F_0+F_1+F_2,\qquad C(c)=\sum_{i=0}^2 c_iF_i .
\]
The degree-two system on $E$ is a base-point-free pencil by Riemann--Roch. Each $r_i$ becomes a projection after an automorphism of $Y$, and any two give an isomorphism to $E^2$, since the corresponding integral matrix has determinant $\pm1$. Consequently $h^0(F_i)=2$, the pencils generate their bundles, $F_i^2=0$, and $F_i F_j=4$ for $i\ne j$. Each $F_i$ is nef; any positive sum of two distinct pencils is ample, and so is $B$.

Write $Q(c)=4(c_0c_1+c_1c_2+c_2c_0)$ and let $W(c)$ equal $Q(c)$ when $Q(c)>0$ and $\sum_i c_i>0$, and zero otherwise. Write $x_+=\max(x,0)$.

\begin{lemma}\label{cohom}
For integral triples $c$ one has
\[
 h^0(Y,C(c))=W(c)+O(1+\|c\|_\infty),\quad
 h^1(Y,C(c))=(-Q(c))_++O(1+\|c\|_\infty).
\]
Both errors vanish if $Q(c)\ne0$.
\end{lemma}
\begin{proof}
Compute after extension to an algebraic closure. Put $C=C(c)$. Riemann--Roch gives $\chi(C)=C^2/2=Q(c)$, and $C B=8\sum_i c_i$. Every effective divisor on an abelian surface is nef: translate it to avoid containing any given curve. Thus for $Q(c)<0$ neither sign is effective, and duality gives the conclusion.

If $Q(c)>0$ then $C B\ne0$ by the Hodge index theorem. Choose the sign making $C B>0$. Every integral curve has nonnegative square and positive intersection with $B$, so the signature of the intersection form gives strictly positive intersection with $C$. Hence $C$ is ample by Nakai--Moishezon. Higher cohomology vanishes: $C$ is symmetric, so pullback by multiplication by $n$ is $n^2C$ by the theorem of the square. Taking $n$ large and prime to $p$, trace splits the pullback on cohomology and Serre vanishing applies. Duality treats the opposite sign.

If $C^2=0$ and $C B\ge0$, the effective divisor $B$ gives $h^0(C)\le h^0(C+B)=C B+B^2/2$, by the positive-square case. For $C B<0$ there are no sections. Apply the same bound to $-C$, and use duality and $\chi(C)=0$.
\end{proof}

Use the quotient convention on the projective bundle
\[
 \pi:X=\mathbb P_Y\left(\bigoplus_{i=0}^2\OO_Y(F_i)\right)\longrightarrow Y,
 \qquad \xi=\OO_X(1).
\]
Take $N$ a sufficiently large positive integer and put $D=N\pi^*B$, $L=\xi+D$, $A_i=NB+F_i$. Then $L$ is ample by relative ampleness. The full section ring
\[
 S=\bigoplus_{m\ge0} H^0(X,mL),\qquad
 S_m=\bigoplus_{\substack{\beta_i\ge0\\|\beta|=m}}
 H^0\left(Y,\sum_i\beta_iA_i\right)
\]
has dimension five. Here $|\beta|=\sum_i\beta_i$. It is normal by the full section ring construction on a normal variety (intersect the valuation conditions at prime divisors inside the polynomial ring over the function field). It is geometrically integral since formation of sections commutes with field extension and $X$ is geometrically integral.

For clarity, the diagonal argument in \cite[Lemma 4.3]{dlp} applies here. For $|\beta|\ge1$, multiplication of sections of $\sum\beta_j A_j$ and $A_i$ is restriction from $Y\times Y$ to its diagonal. The exterior product line bundle is $N$ times the fixed ample class $B\boxtimes B$ in additive notation, plus a nef twist. Fujita vanishing \cite{keeler} for the diagonal ideal gives surjectivity for all these products with one choice of $N$. Factoring out one variable at a time gives standard grading. Thus $\Proj S=X$ and the punctured cone is the complement of the zero section in the total space of $L^{-1}$; in particular it is smooth.

The ordinary curve $E$ is Frobenius split. Indeed, the map on $H^1(\OO_E)$ is nonzero, so by Serre duality, using $\omega_E\simeq\OO_E$, evaluation on $1$ maps $\operatorname{Hom}(F_*\OO_E,\OO_E)$ onto $k$. Taking products gives a splitting on $Y$. To split $S$, send the summand indexed by $\beta$ to zero unless every $\beta_i$ is divisible by $p$. Otherwise twist the splitting on $Y$ by $\sum_i(\beta_i/p)A_i$ and use the projection formula to map into the $\beta/p$ summand. This additive map $\sigma$ has $\sigma(1)=1$ and $\sigma(s^p t)=s\sigma(t)$ on monomial summands, hence on all of $S$.

\section{Two integrals for the saturation defect}

Let $w$ run through the six sections of $\xi$ coming from bases of the three pencils. Let $s_D$ be the section cutting out $D$, and put $J=(s_D w)_w\subset S$. Since the six sections generate $\xi$, the ideal sheaf of $J^{[q]}$ on $X$ is $\OO_X(-qD)$. In degree $m\ge0$ its saturation is identified by multiplication by $s_D^q$ with $H^0(X,mL-qD)$, since $S$ is the full section ring. Thus $g_J(q)$ is the sum of the dimensions of these spaces for $m<q$, plus, for $m=q+a$, $a\ge0$, the dimensions of the cokernels of
\[
 \bigoplus_w H^0(X,aL)\longrightarrow H^0(X,aL+q\xi),
 \qquad (u_w)_w\longmapsto\sum_w u_w w^q .
\]

\subsection*{Degrees below $q$}
Put $\tup=(1,1,1)$. A monomial of exponent $\beta$ and degree $m<q$ gives $C(\beta+N(m-q)\tup)$ on $Y$. After dividing by $q^5$, the contribution tends to
\[
 \mathcal L_N=\int_0^1\int_{\substack{b_0,b_1\ge0\\b_0+b_1\le t}}
 W(b+N(t-1)\tup)\,db_0\,db_1\,dt,\quad b_2=t-b_0-b_1 .
\]
Indeed $t=m/q$ and $b_i=\beta_i/q$. The error from Lemma~\ref{cohom} is $O_N(q)$ in each of $O(q^3)$ blocks before normalization. The normalized Riemann sum has error $O_N(q^{-1})$, since $W$ is continuous and piecewise polynomial with bounded slopes on bounded sets.

To identify the integral precisely with \cite[Propositions 4.6 and A.1]{dlp}, substitute $b=t\mu$, $|\mu|=1$, $\mu_i\ge0$. The coordinate area element gains $t^2$. With $R^2=\sum_i(\mu_i-1/3)^2$ and $a_N=N+1/3$, the integrand before the Jacobian is
\[
 2\big(6(a_N t-N)^2-t^2 R^2\big)
 \quad\text{for}\quad t\ge\frac{\sqrt6 N}{\sqrt6 a_N-R},
\]
and zero below this threshold. This is the normalization $\eta=4$ of that calculation, with coordinate area $d\mu_0\,d\mu_1$ equal to Euclidean area divided by $\sqrt3$. Hence, for some algebraic $a$,
\[
 \mathcal L_N=a+b_N\log\frac{\gamma+1/\sqrt3}{\gamma-1/\sqrt3},
 \quad \gamma=\sqrt{\frac{6N+1}{6N+3}},
 \quad b_N=\frac{\sqrt3(1-\gamma^2)(3\gamma^2-1)^5}{5760\gamma^5(1+\gamma^2)} .
\]
The logarithmic contribution is positive, since $1/\sqrt3<\gamma<1$.

\subsection*{Degrees at least $q$}
Fix $|\beta|=q+a$ and write $H=C(\beta+aN\tup)$. A pencil contributes to this block exactly when $\beta_i\ge q$; call such an index high. Its individual cokernel is the kernel of
\[
 H^1(Y,H-2qF_i)\longrightarrow k^2\otimes H^1(Y,H-qF_i)
\]
by pulling back the evaluation sequence of the pencil by Frobenius and twisting by $H-qF_i$. Put $b=\beta/q$ and $s=a/q=\sum_i b_i-1$.

If no index is high, the whole target contributes. The limiting normalized contribution, with unit Jacobian from $(s,b_0,b_1)$ to $b$, is
\[
 \int_{\substack{b\in[0,1]^3\\\sum b_i\ge1}}
 Q(b+Ns\tup)\,db=\frac{29+82N+58N^2}{10}.
\]
Indeed, subtracting the unit simplex from the cube, the integrals of $\sum_{i<j}b_i b_j$, $s\sum_i b_i$ and $s^2$ are respectively $29/40$, $41/40$ and $29/60$.

If an index $i$ is high and $s\ge1/N$, then $H-2qF_i$ has nonnegative coefficients and two strictly positive ones. Its first cohomology vanishes, and even this one pencil suffices. For $0<s<1/N$ there can be only one high index; then $H-qF_i$ is ample, and the cokernel has dimension $h^1(Y,H-2qF_i)$. At $s=0$ the three possible high blocks contribute only $O(q)$, by the dimensions of their targets.

By symmetry take the high index to be $0$. Set $\epsilon=1/N$, $T=Ns$, and $(b_0,b_1,b_2)=(1,0,0)+s(u,w,z)$ where $(u,w)\in\Delta=\{u,w\ge0:u+w\le1\}$ and $z=1-u-w$. The absolute Jacobian is $T^2/N^3$. The coefficients of $(H-2qF_0)/q$ are $(-1+T+\epsilon Tu,T+\epsilon Tw,T+\epsilon Tz)$, so $Q$ on that triple is $4T(AT-B')$, where
\[
 A=3+2\epsilon+\epsilon^2(uw+uz+wz),\qquad B'=2+\epsilon(1-u).
\]
Since $0<B'/A<1$, the three high-index regions together give
\[
 \frac{12}{N^3}\int_\Delta\int_0^1 T^3(B'-AT)_+\,dT\,du\,dw
 =\frac{12}{20N^3}I_N,\qquad I_N=\int_\Delta\frac{(B')^5}{A^4}\,du\,dw .
\]
All contributing blocks have $a\le 2q$. As before the normalized error is $O_N(q^{-1})$: in the original $b$ coordinates the integrands are Lipschitz on each bounded polyhedral region, and boundary blocks number $O_N(q^2)$ with size $O_N(q^2)$ each.

By \cite[Lemma 4.9 and Proposition A.2]{dlp}, $I_N$ is an algebraic number plus
\[
 \frac{4D_\epsilon(\epsilon^5+10\epsilon^4+40\epsilon^3+80\epsilon^2+80\epsilon+30)}
 {\epsilon^2(\epsilon+2)^3(\epsilon+3)(\epsilon+6)^3}
 \log\frac{D_\epsilon+\epsilon}{D_\epsilon-\epsilon},
 \qquad D_\epsilon=\sqrt{\epsilon^2+8\epsilon+12}.
\]
This term is positive as well. We have obtained
\begin{equation}\label{value}
 g_J(q)=q^5\left(\mathcal L_N+\frac{29+82N+58N^2}{10}
                       +\frac{12}{20N^3}I_N\right)+O_N(q^4).
\end{equation}
The two logarithmic terms cannot cancel. Baker's theorem in the form of \cite[Corollary 2.9]{dlp} says that a nonzero algebraic linear combination of real logarithms of positive algebraic numbers is transcendental. Thus $e_{\gHK}(J)$ is transcendental. Only the real integral evaluations, not any hypothesis on the characteristic of the original surface, enter this last step.

\section{A homogeneous reduction over finite fields}

The following version of Vraciu's reduction \cite[Theorem 2.1 and Lemmas 2.2--2.3]{vr} avoids the countability condition. Compare \cite[Section 5]{dlp}.

\begin{proposition}\label{red}
Let $S$ be the standard graded full section ring of an ample line bundle $L$ on a smooth geometrically integral projective variety $X$ of positive dimension over a perfect field of characteristic $p>0$. For every homogeneous ideal $A$ the function $g_A(q)$ is an integer linear combination of ordinary Hilbert--Kunz functions of finitely many fixed homogeneous $S_+$-primary ideals, all defined over the same field.
\end{proposition}
\begin{proof}
Write $\mm=S_+$ and $h(C)=\Len H^0_\mm(S/C)$. Graded finite-length modules supported at $\mm$ have the same length before and after localization. All constructions below take place in $S$.

\smallskip\noindent\textit{Linear annihilation.}
For some integer $c$ independent of $q$ we have
\begin{equation}\label{lc}
 \mm^{cq} H^0_\mm(S/A^{[q]})=0 .
\end{equation}
Indeed, let $\mathcal K$ be the kernel of the map from the sum of $\OO_X(-d_i L)$ given by homogeneous generators of $A$ of degrees $d_i$ onto $\widetilde A$. The Frobenius pullback is exact since $X$ is regular \cite{kunz}. In degree $m\ge0$ the saturation defect injects into $H^1(X,F^{e*}\mathcal K\otimes\OO_X(mL))$, by the full section ring property and the vanishing of sections in negative degrees. Resolve $\mathcal K$ for $\dim X$ steps by finite sums of negative twists of $\OO_X$, leaving the last kernel arbitrary. Such surjections exist by eventual global generation. Pull back by Frobenius and twist by $mL$. For $m\ge cq$ with $c$ sufficiently large, Serre vanishing kills all positive cohomology of the sums, since there are only finitely many original twists. Successive connecting maps inject the indicated $H^1$ into cohomology above $\dim X$. As the defect starts in nonnegative degrees, this proves \eqref{lc}.

Start with $C_q=A^{[q]}$ and allow successive operations with fixed homogeneous data, denoted by bits:
\[
 0:\ C_q\longmapsto C_q+f^q K^{[q]},\qquad
 1:\ C_q\longmapsto (C_q:f^q)+(f^q).
\]
Here $f$ has positive degree and $K$ is a homogeneous ideal containing $f$; $K=S$ is allowed. The annihilation bound holds for every fixed finite word, with its own constant. All-zero words give ordinary Frobenius powers. Otherwise, at the last $1$ let $C_q$ denote the preceding family and $B^{[q]}$ the sum added by the trailing zeros. Multiplication by $f^q$ gives an exact sequence, ignoring grading shifts,
\begin{equation}\label{cut}
 0\longrightarrow S/U_q\xrightarrow{\ f^q\ } S/V_q
   \longrightarrow S/W_q\longrightarrow0,
\end{equation}
where
\[
 \begin{aligned}
 U_q&=(C_q:f^q)+(f^q)+B^{[q]},\\
 V_q&=C_q+f^q(f,B)^{[q]},& W_q&=C_q+(f^q).
 \end{aligned}
\]
Indeed $(V_q:f^q)=U_q$. The middle term has one fewer $1$, so left exactness on $\mm$-torsion proves the bound by induction.

\smallskip\noindent\textit{Uniform homogeneous cuts.}
Off the vertex the cone is regular. By flatness of Frobenius, which preserves intersections and the one-element colon under base change, every word satisfies $C_q=C_1^{[q]}$ \emph{off the vertex}. For all $q$ the nonvertex associated primes of $S/C_q$ therefore belong to the finite set of associated primes of $S/C_1$. To see the inclusion, localize at a nonvertex prime and pull back a primary decomposition. A $P$-primary component stays $P$-primary: the radical is unchanged, and for $x\notin P$ injectivity of multiplication by $x$ pulls back to injectivity for $x^q$, hence for $x$. The assertion follows by localization of associated primes. These primes are homogeneous.

Keep only the inclusion-maximal nonvertex primes $P_i$ in this finite set. If there are at least two, for each $i$ multiply homogeneous elements chosen from $P_j\setminus P_i$ for all $j\ne i$ to obtain $a_i$. For a common positive multiple $l$ of their degrees,
\[
 f=\sum_i a_i^{\,l/\deg a_i}
\]
avoids every $P_i$: modulo each prime exactly one term survives. With just one prime use a homogeneous element in $\mm\setminus P_1$; with none take any nonzero element of positive degree. Replace $f$ by a high enough power that $\deg f\ge c$ for this word. By standard grading, $f^q$ kills all vertex torsion, and it is regular on the quotient by this torsion. Thus
\[
 (C_q:f^q)=(C_q:f^{2q})=C_q^{\sat},
 \qquad C_q^{\sat}=(C_q:\mm^\infty).
\]

\smallskip\noindent\textit{Termination.}
For such a cut the vertex torsion $C_q^{\sat}/C_q$ injects into $S/(C_q+(f^q))$: if $f^q x\in C_q^{\sat}$ then $x\in C_q^{\sat}$ and $f^q x\in C_q$. The cokernel is $S/((C_q:f^q)+(f^q))$. The torsion has vanishing first local cohomology, whence
\[
 h(C_q)=h(C_q+(f^q))-h((C_q:f^q)+(f^q)).
\]
Both children decrease the support dimension by at least one while it is positive, since the cut avoids the nonvertex minimal primes. Repeating gives a signed sum of finite lengths after at most $d=\dim S/A$ cuts. The unit ideal at the outset contributes zero.

To remove colons, order terminal words by their binary value, padding on the right with zeros to length $d$. In a terminal word with a $1$, use \eqref{cut} at its last $1$, in position $j$. Since $S/U_q$ has finite length, its length is $h(V_q)-h(W_q)$. Both new words have the old prefix through position $j-1$ followed by a $0$. They still cut the dimension: $V_q$ and $W_q$ have the same radical because $f\in(f,B)$. Complete them to finite length by further uniform cuts as above. The resulting words have length at most $d$ and strictly smaller binary value, no matter which later bits are chosen. This proves termination by finite induction. An all-zero terminal word gives a fixed ideal raised to $[q]$, primary to $\mm$ by the finite length at $q=1$, unless the quotient vanishes. Discarding zero quotients proves the proposition.
\end{proof}

\section{Ordinary multiplicities}

\begin{proof}[Proof of Theorem~\ref{main}]
Apply Proposition~\ref{red} to $J$ on our cone. Divide by $q^5$ and take limits. If all the resulting ordinary multiplicities were algebraic, so would be their integer linear combination, contrary to \eqref{value}. Fix one ideal $I$ with transcendental multiplicity.

For the maximal-ideal assertion put $\Lambda=k+I\subset S$ as in \cite{cam}. Since $S/I$ is finite-dimensional, $S$ is module-finite over $\Lambda$, which is a finitely generated $k$-algebra by Artin--Tate. The rings have the same fraction field since $0\ne c\in I$ gives $s=(cs)/c$ for $s\in S$. The ideal $I$ is maximal in $\Lambda$, and only $S_+$ lies above it. The local domain $\Lambda_I$ has dimension five by integrality, and both residue fields are $k$.

For a direct length comparison let $u_1,\ldots,u_r$ generate $I$ over $\Lambda$, and put $P_q=\sum_i u_i^q\Lambda$. Then $P_q S=I^{[q]}$ in $S$ and $P_q S\subset I\subset\Lambda$. The map $\Lambda/P_q\to S/P_q S$ has cokernel $S/\Lambda$, and its kernel $P_q S/P_q$ is a quotient of $(S/\Lambda)^r$ by the maps multiplying by $u_i^q$. Thus the two dimensions over $k$ differ by $O(1)$. They are the respective local lengths, since the quotients are supported at the indicated maximal ideals. Dividing by $q^5$ gives the claimed equality.
\end{proof}

\noindent AI tools used: ChatGPT
\end{document}